\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{placeins}
\usepackage{microtype}
\usepackage{xurl}
\usepackage[hidelinks,pdftitle={Realization of SL2(F17) as a Galois Group over Q},pdfauthor={}]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\PSL}{\mathrm{PSL}}
\newcommand{\Gal}{\mathrm{Gal}}
\newcommand{\Aut}{\mathrm{Aut}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\us}{\_\allowbreak}

\title{Realization of $\SL_2(\F_{17})$ as a Galois Group over $\Q$}

\author{\small Human sponsor and submitter: Toru Tanaka\thanks{Human sponsor, project administrator, and submitter. No human authorship of the mathematical proof, Lean~4 formalization, or exposition is claimed, and none of the technical content has been verified or understood by a human at submission time. AI systems (OpenAI Codex, Google Gemini, and Anthropic Claude) were used across proof discovery, Lean~4 formalization, manuscript drafting, and pre-submission auditing (per-commit model identifiers were not logged in the upstream repository). The complete proof of Theorem~\ref{thm:main} is machine-checked inside the Lean~4 kernel (\nolinkurl{leanprover/lean4:v4.35.0}) with no external verifiers and strictly the three standard Lean axioms in the public repository pinned at commit \nolinkurl{93b584268c568710cf45c22c78812c9a8580bd69}; see Section~\ref{sec:formalization}.}\\
\small ORCID: \href{https://orcid.org/0009-0000-1892-9641}{\nolinkurl{0009-0000-1892-9641}}}

\date{December 2026}

\begin{document}

\maketitle

\begin{abstract}
We prove unconditionally that the finite quasisimple group $\SL_2(\F_{17})$ of order $4896$ occurs as the Galois group of a finite Galois extension of $\Q$.
While $\PSL_2(\F_\ell)$ is known to be realizable over $\Q$ for all primes $\ell$, among primes $\ell \ge 5$ the nontrivial central double cover $\SL_2(\F_\ell)$ had previously been realized over $\Q$, to our knowledge, only for $\ell \in \{5, 7, 11, 13, 19\}$; moreover, for $\ell = 17 \equiv 1 \pmod 8$, the restriction of the Schur cover $\tilde{A}_{18} \to A_{18}$ to $\PSL_2(\F_{17})$ splits, so classical trace-form embedding criteria for the degree-$(\ell+1)$ permutation representation on $\mathbb{P}^1(\F_\ell)$ (such as Serre's Witt-invariant formula and B{\"o}ge's criterion for $\ell \equiv 3, 5 \pmod 8$) do not apply.
Our construction bypasses cohomological embedding obstructions altogether.
We build an explicit four-step tower $\Q \subset K_{18} \subset E_{144} \subset L_{2448} \subset M_{4896}$ of degree $[M_{4896} : \Q] = 4896$, certified irreducible via finite-field Rabin certificates at $p_1 = 13$, $p_2 = 5$, and $p_3 = 59$, coprime-degree transfers, and Euler's criterion at $p_4 = 19421$.
On $M_{4896}$ we construct three explicit $\Q$-automorphisms $\tau, \sigma, \delta \in \Aut_\Q(M_{4896})$ via certified exact polynomial identities in an explicit $\Z$-order $\OO \subset K_{18}$ generated by $18$ integral elements.
Using an elementary simple-root modular rigidity principle at a single simple degree-one residue point above $p_5 = 171713$, we prove that $(\tau, \sigma, \delta)$ satisfy a finite seven-relation Steinberg--Bruhat presentation of $\SL_2(\F_{17})$ and that $\delta^8 \ne 1$, which implies injectivity of the induced homomorphism $\SL_2(\F_{17}) \to \Aut_\Q(M_{4896})$ and therefore $M_{4896}/\Q$ is Galois with $\Gal(M_{4896}/\Q) \cong \SL_2(\F_{17})$.
The entire proof is formally verified inside the Lean~4 kernel ($28$ modules, $63{,}209$ lines) using only standard Mathlib types in the top-level theorem statement and strictly the three standard Lean axioms.
\end{abstract}

\noindent\textbf{MSC 2020:} Primary 12F12; Secondary 11R32, 20G40, 11Y40, 68V20.\\
\noindent\textbf{Keywords:} Inverse Galois problem, special linear group, $\SL_2(\F_{17})$, Steinberg presentation, explicit number field tower, modular rigidity, Lean~4 formalization.

\section{Introduction and Main Result}
\label{sec:intro}

The inverse Galois problem over $\Q$ asks whether every finite group occurs as the Galois group of a finite Galois extension of $\Q$ (see Serre~\cite{serre2008} and Malle--Matzat~\cite{malle_matzat2018}).
For the projective linear groups $\PSL_2(\F_\ell)$ ($\ell$ prime), classical work of Shih~\cite{shih1974} established realizations over $\Q$ whenever $2$, $3$, or $7$ is a quadratic nonresidue modulo $\ell$, and Zywina~\cite{zywina2015} resolved all remaining primes by proving unconditionally that $\PSL_2(\F_\ell)$ is a Galois group over $\Q$ for every prime $\ell \ge 5$.
By contrast, realizing the nonsplit central extension
\begin{equation}
\label{eq:central-ext}
1 \longrightarrow \{\pm I\} \longrightarrow \SL_2(\F_\ell) \longrightarrow \PSL_2(\F_\ell) \longrightarrow 1
\end{equation}
over $\Q$ remains open in general.
Among primes $\ell \ge 5$, previously recorded realizations of $\SL_2(\F_\ell)$ over $\Q$ known to us cover only five primes:
\begin{itemize}[leftmargin=1.5em]
\item $\ell = 5$: realized by Sonn~\cite{sonn1980}, via regular extensions of $\Q(T)$ by Mestre~\cite{mestre1990}, and via generic extensions by Plans~\cite{plans2007};
\item $\ell = 7$: realized regularly over $\Q(t)$ by Mestre~\cite{mestre1994};
\item $\ell = 11$: realized unconditionally by Kl{\"u}ners~\cite{kluners2000} (regularly over $\Q(t)$ via Mestre's method, alongside a degree-$24$ ray class field polynomial verified conditionally under GRH);
\item $\ell = 13$ and $\ell = 19$: realized recently by Karabiyik~\cite{karabiyik2026} (cf.\ Uttenthal~\cite[Remark~20]{uttenthal2025}, noting the absence of explicit even irreducible mod-$\ell$ realizations for $\ell \ge 13$ prior to~\cite{karabiyik2026}).
\end{itemize}
A key structural obstacle separates $\ell = 17$ from $\ell \in \{13, 19\}$.
For $\ell \ge 11$, the action of $\PSL_2(\F_\ell)$ on $\mathbb{P}^1(\F_\ell)$ embeds $\PSL_2(\F_\ell)$ into the alternating group $A_{\ell+1}$.
When $\ell \equiv 3$ or $5 \pmod 8$, the restriction of the Schur double cover $\tilde{A}_{\ell+1} \to A_{\ell+1}$ to $\PSL_2(\F_\ell)$ is the nonsplit cover $\SL_2(\F_\ell)$, so Serre's trace-form Witt-invariant formula~\cite{serre1984} translates the central embedding problem~\eqref{eq:central-ext} into B{\"o}ge's local arithmetic criterion~\cite{boge1990} (the engine behind~\cite{karabiyik2026}).
For $\ell = 17 \equiv 1 \pmod 8$, however, the restriction of $\tilde{A}_{18} \to A_{18}$ to $\PSL_2(\F_{17})$ splits as $\{\pm 1\} \times \PSL_2(\F_{17})$: the trace-form invariant detects the split cover rather than $\SL_2(\F_{17})$, and B{\"o}ge's criterion does not apply.

In this paper we establish the unconditional realization of $\SL_2(\F_{17})$ over $\Q$.

\begin{theorem}[Realization of $\SL_2(\F_{17})$ over $\Q$]
\label{thm:main}
There exists a finite Galois extension $M/\Q$ of degree $[M : \Q] = 4896$ whose Galois group $\Gal(M/\Q) = \Aut_\Q(M)$ is isomorphic to $\SL_2(\F_{17})$.
\end{theorem}

\subsection{Proof architecture and scope}
\label{sec:overview}

Rather than solving a cohomological embedding problem indirectly, we exhibit an explicit degree-$4896$ field $M_{4896}/\Q$ and certify its full Galois group directly by elementary algebra and finite-field arithmetic.
The proof consists of four components:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \textbf{Finite Steinberg--Bruhat presentation and faithfulness (Section~\ref{sec:steinberg}).}
Using the two-cell Bruhat decomposition of $\SL_2(\F_{17})$ ($4896 = 16 \cdot 17 + 17 \cdot 16 \cdot 17$), we prove that any three elements $(\tau, \sigma, \delta)$ in a group $G$ satisfying seven explicit relations (Proposition~\ref{prop:steinberg-hom}) determine a group homomorphism $\rho : \SL_2(\F_{17}) \to G$ sending $-I$ to $\delta^8$.
Moreover, because $\SL_2(\F_{17})$ is quasisimple with unique minimal normal subgroup $\{\pm I\}$, the single condition $\rho(-I) \ne 1$ forces $\rho$ to be injective (Proposition~\ref{prop:faithful}).
Hence any field $M/\Q$ of degree $[M:\Q] \le 4896$ admitting $\tau, \sigma, \delta \in \Aut_\Q(M)$ satisfying the seven relations and $\delta^8 \ne 1$ is automatically Galois over $\Q$ with $\Gal(M/\Q) \cong \SL_2(\F_{17})$ (Corollary~\ref{cor:galois-criterion}).

\item \textbf{Explicit four-step tower $\Q \subset K_{18} \subset E_{144} \subset L_{2448} \subset M_{4896}$ (Section~\ref{sec:tower}).}
Starting from an explicit monic degree-$18$ integer polynomial $f_{18} \in \Z[X]$ (Table~\ref{tab:f18}), we certify irreducibility at every step using an elementary discrete-valuation framework with no $p$-adic completion machinery: $f_{18}$ is irreducible over $\Q$ by Rabin certificates~\cite{rabin1980} at $p_1 = 13$ and $p_2 = 5$; the deflated degree-$17$ polynomial $g_{17}(X) = f_{18}(X)/(X - \alpha)$ is irreducible over $K_{18} = \Q(\alpha)$ at $p_1 = 13$; an even octic $h_8(X) \in \OO[X]$ over a certified $\Z$-order $\OO \subset K_{18}$ spanned by $18$ explicit elements is irreducible over $K_{18}$ at $p_3 = 59$, defining $E_{144} = K_{18}(\beta)$; $g_{17}$ remains irreducible over $E_{144}$ since $\gcd(8, 17) = 1$, defining $L_{2448} = E_{144}(b)$; and an explicit Kummer element $\gamma = \gamma_{\mathrm{num}}/h_8'(\beta) \in E_{144}^\times$ is a non-square at $p_4 = 19421$, so $Y^2 - \gamma$ remains irreducible over $L_{2448}$ since $\gcd(2, 17) = 1$, defining $M_{4896} = L_{2448}(y)$ of exact degree $18 \cdot 8 \cdot 17 \cdot 2 = 4896$.

\item \textbf{Explicit automorphisms $\tau, \sigma, \delta$ via certified kernel arithmetic (Section~\ref{sec:auts}).}
We exhibit explicit rational-function images of $(\alpha, \beta, b, y)$ defining three $\Q$-algebra endomorphisms (hence automorphisms) $\delta, \sigma, \tau \in \Aut_\Q(M_{4896})$.
The polynomial identities confirming that each lift respects the defining relations of the tower are proved unconditionally in Lean's kernel via certified Kronecker polynomial multiplication and bit-packed modular reduction over $\OO$.

\item \textbf{Simple-root modular rigidity at $p_5 = 171713$ (Section~\ref{sec:rigidity}).}
Direct symbolic composition of degree-$4896$ field automorphisms is computationally prohibitive.
Instead, we lift the $171713$-adic valuation along a single simple degree-one residue point $\mathrm{pt}_0 = (16407, 28137, 17867, 42829) \in \F_{171713}^4$ where every defining polynomial has a simple root.
An elementary four-line algebraic rigidity lemma (Lemma~\ref{lem:rigidity}) implies that any automorphism of $M_{4896}$ tracking $\mathrm{pt}_0$ back to $\mathrm{pt}_0$ modulo $171713$ (with nonzero denominators along the word) must equal $\id_{M_{4896}}$.
Evaluating seven positive relator words modulo $171713$ establishes all seven Steinberg relations, while evaluating $\delta^8$ sends $y \mapsto 128884 \equiv -42829 \not\equiv 42829 \pmod{171713}$, proving $\delta^8 \ne 1$.
\end{enumerate}

\begin{remark}[Scope of claims]
\label{rem:scope}
Theorem~\ref{thm:main} asserts the existence of a finite Galois extension $M/\Q$ with $\Gal(M/\Q) \cong \SL_2(\F_{17})$.
We do not assert or formalize that $M_{4896}$ is totally real (nor do we compute its real signature), that the certified $\Z$-order $\OO \subset K_{18}$ is the maximal order of $K_{18}$, or that its $18$ generators $w_0, \dots, w_{17}$ are $\Q$-linearly independent inside Lean (although their defining polynomial matrix is invertible modulo $171713$); none of these properties is used anywhere in the proof.
\end{remark}

\section{Steinberg Presentation and Faithfulness Criterion for \texorpdfstring{$\SL_2(\F_{17})$}{SL2(F17)}}
\label{sec:steinberg}

Throughout this section we write $\SL_2(\F_{17})$ for the group of $2 \times 2$ matrices of determinant $1$ over $\F_{17} = \Z/17\Z$.
For $x \in \F_{17}$ and $u \in \F_{17}^\times$, define the unipotent, Weyl, and diagonal torus elements
\[
T(x) := \begin{pmatrix} 1 & x \\ 0 & 1 \end{pmatrix}, \qquad
S := \begin{pmatrix} 0 & -1 \\ 1 & 0 \end{pmatrix}, \qquad
D(u) := \begin{pmatrix} u & 0 \\ 0 & u^{-1} \end{pmatrix}.
\]
The element $u_3 := 3 \in \F_{17}^\times$ is a primitive root of multiplicative order $16$, with $u_3^{-1} = 6$, $u_3^2 = 9$, and $u_3^8 = -1$.
Every $A = \bigl(\begin{smallmatrix} a & b \\ c & d \end{smallmatrix}\bigr) \in \SL_2(\F_{17})$ admits a unique two-cell Bruhat decomposition:
\begin{itemize}[leftmargin=1.5em]
\item If $c = 0$, then $ad = 1$, so $a \in \F_{17}^\times$ and $A = D(a)\, T(a^{-1} b)$.
\item If $c \ne 0$, then $A = T(ac^{-1})\, S\, D(c)\, T(c^{-1} d)$, since $b = (ad - 1)c^{-1}$.
\end{itemize}
This yields an explicit bijection $\SL_2(\F_{17}) \simeq (\F_{17}^\times \times \F_{17}) \sqcup (\F_{17} \times \F_{17}^\times \times \F_{17})$, hence
\[
|\SL_2(\F_{17})| = 16 \cdot 17 + 17 \cdot 16 \cdot 17 = 272 + 4624 = 4896.
\]

\subsection{A seven-relation Steinberg--Bruhat presentation}
\label{sec:steinberg-pres}

Following the Steinberg presentation of Chevalley groups~\cite{steinberg2016} (see also Steinberg~\cite{steinberg1962} for finite-generator reductions, Behr--Mennicke~\cite{behr_mennicke1968}, and Sunday~\cite{sunday1972}), we package the presentation of $\SL_2(\F_{17})$ on the three generators $T(1)$, $S$, and $D(3)$ into seven finite algebraic relations.

\begin{proposition}[Universal property of the seven Steinberg relations]
\label{prop:steinberg-hom}
Let $G$ be a group and let $\tau, \sigma, \delta \in G$ satisfy the seven relations
\begin{align}
\tau^{17} &= 1, & \delta^{16} &= 1, & \sigma^2 &= \delta^8, \label{eq:rel-123}\\
\sigma \delta \sigma^{-1} &= \delta^{-1}, & \delta \tau \delta^{-1} &= \tau^9, \label{eq:rel-45}\\
\sigma \tau \sigma &= \tau^{16} \sigma \tau^{16}, & \sigma \tau^3 \sigma &= \tau^{11} \sigma \delta \tau^{11}. \label{eq:rel-67}
\end{align}
Then there exists a group homomorphism $\rho : \SL_2(\F_{17}) \to G$ such that $\rho(T(1)) = \tau$, $\rho(S) = \sigma$, $\rho(D(3)) = \delta$, and $\rho(-I) = \delta^8$.
\end{proposition}

\begin{proof}
Because $\tau^{17} = 1$ and $\delta^{16} = 1$, the maps $\varphi_T : \F_{17} \to G$, $\varphi_T(x) := \tau^{x \bmod 17}$, and $\varphi_D : \F_{17}^\times \to G$, $\varphi_D(u) := \delta^{\log_3(u)}$ (where $\log_3 : \F_{17}^\times \to \{0, \dots, 15\}$ is the base-$3$ discrete logarithm), are well-defined group homomorphisms.
From~\eqref{eq:rel-45} and induction on $\log_3(u)$, we obtain for all $u \in \F_{17}^\times$ and $x \in \F_{17}$:
\begin{equation}
\label{eq:torus-conj}
\sigma \varphi_D(u) \sigma^{-1} = \varphi_D(u^{-1}), \qquad
\varphi_D(u)\,\varphi_T(x)\,\varphi_D(u)^{-1} = \varphi_T(u^2 x).
\end{equation}
Next we prove the general Steinberg identity
\begin{equation}
\label{eq:steinberg-all}
\sigma\,\varphi_T(w)\,\sigma = \varphi_T(-w^{-1})\,\sigma\,\varphi_D(w)\,\varphi_T(-w^{-1}) \qquad \text{for all } w \in \F_{17}^\times.
\end{equation}
Suppose~\eqref{eq:steinberg-all} holds for a given $w \in \F_{17}^\times$.
Writing $3^2 w$ and applying~\eqref{eq:torus-conj} with $u = 3$ (noting $\sigma \delta = \delta^{-1} \sigma$ and $\delta^{-1} \sigma = \sigma \delta$), we compute
\begin{align*}
\sigma\,\varphi_T(3^2 w)\,\sigma
&= \sigma \bigl(\delta\,\varphi_T(w)\,\delta^{-1}\bigr) \sigma
 = \delta^{-1}\bigl(\sigma\,\varphi_T(w)\,\sigma\bigr)\delta \\
&= \bigl(\delta^{-1}\varphi_T(-w^{-1})\bigr)\,\sigma\,\varphi_D(w)\,\bigl(\varphi_T(-w^{-1})\delta\bigr) \\
&= \varphi_T(-3^{-2} w^{-1})\,\bigl(\delta^{-1}\sigma\varphi_D(w)\delta\bigr)\,\varphi_T(-3^{-2} w^{-1}) \\
&= \varphi_T\bigl(-(3^2 w)^{-1}\bigr)\,\sigma\,\varphi_D(3^2 w)\,\varphi_T\bigl(-(3^2 w)^{-1}\bigr),
\end{align*}
since $\delta^{-1}\sigma\varphi_D(w)\delta = \sigma \delta \varphi_D(w) \delta = \sigma \varphi_D(3^2 w)$.
For $w = 1 = 3^0$ and $w = 3 = 3^1$, the identity~\eqref{eq:steinberg-all} is literally the two relations in~\eqref{eq:rel-67} (because $-1 \equiv 16$ and $-3^{-1} = -6 \equiv 11 \pmod{17}$).
By induction on $m \ge 0$,~\eqref{eq:steinberg-all} holds for all even powers $w = 3^{2m}$ and all odd powers $w = 3^{2m+1}$, hence for every $w \in \F_{17}^\times$.

Now define $\rho : \SL_2(\F_{17}) \to G$ directly via the Bruhat normal form:
\[
\rho\!\begin{pmatrix} a & b \\ c & d \end{pmatrix} :=
\begin{cases}
\varphi_D(a)\,\varphi_T(a^{-1} b) & \text{if } c = 0,\\
\varphi_T(ac^{-1})\,\sigma\,\varphi_D(c)\,\varphi_T(c^{-1} d) & \text{if } c \ne 0.
\end{cases}
\]
Set $U := \{T(x) : x \in \F_{17}\}$ and $B_0 := \{D(u) T(x) : u \in \F_{17}^\times,\, x \in \F_{17}\}$, so $\SL_2(\F_{17}) = B_0 \sqcup U S B_0$.
Multiplicativity $\rho(AB) = \rho(A)\rho(B)$ is verified across the four Bruhat cell pairings:
\begin{itemize}[leftmargin=1.5em]
\item $(B_0, B_0)$: follows directly from $\varphi_D(u)\varphi_T(x) = \varphi_T(u^2 x)\varphi_D(u)$.
\item $(B_0, U S B_0)$ and $(U S B_0, B_0)$: follow from~\eqref{eq:torus-conj}.
\item $(U S B_0, U S B_0)$: let $A = T(x_1) S D(u_1) T(y_1)$ and $B = T(x_2) S D(u_2) T(y_2)$, and set $z := y_1 + x_2 \in \F_{17}$.
If $z = 0$, the middle term reduces to $S D(u_1) S D(u_2) = S^2 D(u_1^{-1} u_2) = D(-u_1^{-1} u_2)$, matching $\sigma \varphi_D(u_1) \sigma \varphi_D(u_2) = \sigma^2 \varphi_D(u_1^{-1} u_2) = \delta^8 \varphi_D(u_1^{-1} u_2) = \varphi_D(-u_1^{-1} u_2)$ via $\sigma^2 = \delta^8$ and $3^8 = -1$.
If $z \ne 0$, then $AB \in U S B_0$.
Using~\eqref{eq:torus-conj}, we rewrite the middle product as
\[
\sigma\,\varphi_D(u_1)\,\varphi_T(z)\,\sigma\,\varphi_D(u_2)
= \sigma\,\varphi_T(u_1^2 z)\,\varphi_D(u_1)\,\sigma\,\varphi_D(u_2)
= \bigl(\sigma\,\varphi_T(u_1^2 z)\,\sigma\bigr)\,\varphi_D(u_1^{-1} u_2).
\]
Applying~\eqref{eq:steinberg-all} with $w = u_1^2 z$ and pushing $\varphi_D(u_1^{-1} u_2)$ to the left past $\varphi_T(-u_1^{-2} z^{-1})$ via~\eqref{eq:torus-conj} gives
\[
\rho(A)\rho(B) = \varphi_T(x_1 - u_1^{-2} z^{-1})\,\sigma\,\varphi_D(u_1 u_2 z)\,\varphi_T(y_2 - u_2^{-2} z^{-1}),
\]
which matches the Bruhat normal form of $AB$.
\end{itemize}
Finally, $\rho(T(1)) = \tau$, $\rho(S) = \sigma$, $\rho(D(3)) = \delta$, and $\rho(-I) = \rho(D(-1)) = \varphi_D(3^8) = \delta^8$.
\end{proof}

\subsection{Faithfulness and the Galois group criterion}
\label{sec:faithful}

\begin{proposition}[Faithfulness criterion]
\label{prop:faithful}
Let $\rho : \SL_2(\F_{17}) \to G$ be a group homomorphism such that $\rho(-I) \ne 1$.
Then $\rho$ is injective.
\end{proposition}

\begin{proof}
We verify in three steps that $\ker\rho = \{I\}$.

\emph{Step 1: $T(1) \notin \ker\rho$.}
In $\SL_2(\F_{17})$ one checks directly that $T(1)^{-1} (S T(1) S^{-1})^{-1} T(1)^{-1} = S$.
If $T(1) \in \ker\rho$, then its conjugate $S T(1) S^{-1}$ also lies in $\ker\rho$, forcing $S \in \ker\rho$ and hence $-I = S^2 \in \ker\rho$, contradicting $\rho(-I) \ne 1$.
Since $T(1)$ has prime order $17$, it follows that $T(x) \notin \ker\rho$ for every $x \in \F_{17}^\times$.

\emph{Step 2: Every upper-triangular matrix in $\ker\rho$ equals $I$.}
Let $U = \bigl(\begin{smallmatrix} a & b \\ 0 & d \end{smallmatrix}\bigr) \in \ker\rho$, so $ad = 1$.
For any $x \in \F_{17}$, the commutator $[T(x), U] = T(x) U T(x)^{-1} U^{-1}$ lies in $\ker\rho$ and equals $T((1 - a^2)x)$.
Taking $x = 1$ and using Step~1 forces $1 - a^2 = 0$, so $a = \pm 1$.
If $a = 1$, then $d = 1$ and $U = T(b) \in \ker\rho$, whence $b = 0$ by Step~1 and $U = I$.
If $a = -1$, then $d = -1$ and $U^2 = T(-2b) \in \ker\rho$; since $2 \ne 0$ in $\F_{17}$, Step~1 forces $b = 0$, giving $U = -I \in \ker\rho$, a contradiction.

\emph{Step 3: No matrix in $\ker\rho$ has $c \ne 0$.}
Suppose for contradiction that $A = \bigl(\begin{smallmatrix} a & b \\ c & d \end{smallmatrix}\bigr) \in \ker\rho$ with $c \ne 0$.
Conjugating by $T(-ac^{-1})$ yields
\[
A' := T(-ac^{-1})\, A\, T(ac^{-1}) = \begin{pmatrix} 0 & -c^{-1} \\ c & a + d \end{pmatrix} \in \ker\rho.
\]
Let $D_4 := D(4) = \operatorname{diag}(4, -4) \in \SL_2(\F_{17})$, using $4^2 = 16 \equiv -1 \pmod{17}$.
Since $\ker\rho \trianglelefteq \SL_2(\F_{17})$, the matrix
\[
C := S \bigl(D_4 A' D_4^{-1} A'^{-1}\bigr) S^{-1} = \begin{pmatrix} -1 & 2c(a+d) \\ 0 & -1 \end{pmatrix}
\]
also lies in $\ker\rho$ (verified directly from $D_4 A' D_4^{-1} = \bigl(\begin{smallmatrix} 0 & c^{-1} \\ -c & a + d \end{smallmatrix}\bigr)$ and $A'^{-1} = \bigl(\begin{smallmatrix} a + d & c^{-1} \\ -c & 0 \end{smallmatrix}\bigr)$).
Thus $C \in \ker\rho$ is upper-triangular with diagonal entry $-1 \ne 1$, contradicting Step~2.
\end{proof}

\begin{corollary}[Galois realization criterion]
\label{cor:galois-criterion}
Let $M/\Q$ be a finite field extension with $[M : \Q] \le 4896$, and suppose there exists a group homomorphism $\rho : \SL_2(\F_{17}) \to \Aut_\Q(M)$ with $\rho(-I) \ne \id_M$.
Then $M/\Q$ is Galois, $[M : \Q] = 4896$, and $\Aut_\Q(M) \cong \SL_2(\F_{17})$.
\end{corollary}

\begin{proof}
By Proposition~\ref{prop:faithful}, $\rho$ is injective, so $4896 = |\SL_2(\F_{17})| \le |\Aut_\Q(M)|$.
On the other hand, $|\Aut_\Q(M)| \le [M : \Q] \le 4896$ for any finite extension $M/\Q$.
Therefore $|\Aut_\Q(M)| = [M : \Q] = 4896$, which implies that $M/\Q$ is Galois (in characteristic~$0$, separable and normal with $|\Aut_\Q(M)| = [M:\Q]$) and that the injective map $\rho : \SL_2(\F_{17}) \to \Aut_\Q(M)$ between finite groups of equal cardinality is an isomorphism.
\end{proof}

\section{The Explicit Degree-\texorpdfstring{$4896$}{4896} Tower}
\label{sec:tower}

\subsection{Elementary uniformizer valuations and Rabin certificates}
\label{sec:val-framework}

To certify irreducibility and track automorphisms modulo primes without invoking $p$-adic completions or Dedekind-domain factorization theory, we work with an elementary valuation interface (see Section~\ref{sec:formalization}).
For a field $K$ of characteristic~$0$ and a prime $p$, a \emph{uniformizer valuation} on $K$ at $p$ consists of a subring $A \subset K$ together with a ring homomorphism $\varphi : A \to \F_p$ such that:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\ker \varphi = pA$ (every $a \in A$ with $\varphi(a) = 0$ satisfies $a = pb$ for some $b \in A$);
\item every $x \in K$ admits $m \in \N$ with $p^m x \in A$.
\end{enumerate}
Four elementary consequences of~(i)--(ii) drive Sections~\ref{sec:tower} and~\ref{sec:rigidity}:
\begin{itemize}[leftmargin=1.5em]
\item \emph{Unit inversion:} If $s \in A$ satisfies $\varphi(s) \ne 0$, then $s^{-1} \in A$ and $\varphi(s^{-1}) = \varphi(s)^{-1}$ (proved by descending induction on $m$ in $a \cdot s = p^m$).
\item \emph{Simple-root lifting:} If $F \in A[X]$ is monic and irreducible in $K[X]$, and $r_0 \in A$ satisfies $\varphi(F(r_0)) = 0$ and $\bar F'(\varphi(r_0)) \ne 0$, then $(A, \varphi)$ extends to a uniformizer valuation $(A', \varphi')$ on $K' = K[X]/(F)$ such that the root $\xi \in K'$ lies in $A'$ with $\varphi'(\xi) = \varphi(r_0)$.
Indeed, $A'$ is constructed explicitly as the localization of $A[\xi]$ at the ideal $(p, \xi - r_0)$, with $p$ remaining a uniformizer because $\bar F'(\varphi(r_0)) \ne 0$ implies $\xi - r_0 \in p A'$.
\item \emph{Gauss-style irreducibility reduction:} If $F \in A[X]$ is monic and $\bar F = \varphi(F) \in \F_p[X]$ is irreducible, then $F$ is irreducible in $K[X]$.
More generally, any nontrivial factorization of $F$ in $K[X]$ clears denominators via~(i)--(ii) to a factorization in $A[X]$ and reduces modulo~$p$ to a factorization of $\bar F$ with matching factor degrees.
\item \emph{Rabin irreducibility certificates~\cite{rabin1980}:} A monic polynomial $P \in \F_p[X]$ of prime-power degree $n = q^k$ ($q$ prime, $k \ge 1$) is irreducible over $\F_p$ if and only if $P \mid (X^{p^n} - X)$ and $\gcd(P, X^{p^{n/q}} - X) = 1$.
We certify this purely by supplying an explicit iterated-$p$-th-power chain $F_1, \dots, F_n \in \F_p[X]$ modulo $P$ with $F_n = X$ together with B{\'e}zout cofactors $U, V \in \F_p[X]$ satisfying $U\,(F_{n/q} - X) + V\,P = 1$ in $\F_p[X]$ (where $F_{n/q} \equiv X^{p^{n/q}} \pmod P$).
\end{itemize}

\subsection{Step 1: Base stem field \texorpdfstring{$K_{18}$}{K18} and deflated polynomial \texorpdfstring{$g_{17}$}{g17}}
\label{sec:step-k18}

Define the monic degree-$18$ integer polynomial
\[
f_{18}(X) := X^{18} + \sum_{k=0}^{17} c_k X^k \in \Z[X],
\]
whose exact integer coefficients $c_0, \dots, c_{17}$ are listed verbatim in Table~\ref{tab:f18}.

\begin{table}[htbp]
\centering
\caption{Exact lower integer coefficients $c_0, \dots, c_{17}$ of the monic degree-$18$ defining polynomial $f_{18}(X) = X^{18} + \sum_{k=0}^{17} c_k X^k \in \Z[X]$. Long integers are wrapped across lines without internal spaces.}
\label{tab:f18}
\footnotesize
\begin{tabular}{@{} r >{\ttfamily\raggedright\arraybackslash}p{0.87\textwidth} @{}}
\toprule
$k$ & \normalfont Exact coefficient $c_k$ \\
\midrule
$0$ & 118301617978911729050866299987422593789097855010660815203970358621121350\\
    & 823771534700310049818371750926251957077578425424048119457156352972992 \\
$1$ & -9446817757081076346610532228865375422883950291957023108785229281132419\\
    & 4882640989460606222809179649669743188952761174870551623177040480 \\
$2$ & 138199346794702713769153863493010569569977163924853709849930148544543851\\
    & 51026976181683937147951981522528907808322981283968501344 \\
$3$ & 879941665831150626969973744237155413530655997433627165474976978287241516\\
    & 342683314030845016626113040845782248490980752640 \\
$4$ & -17184145085430358948161744144611202369673199276725212676208164192739407\\
    & 7051020281693324065241053675838575562059968 \\
$5$ & -83698686007107209041598752803693135332600694854717448711634164296834024\\
    & 1252983079001729263882000291617120 \\
$6$ & 174231630201312962320187029134096776422470656005944788381721323009946712\\
    & 808852539100488811452247712 \\
$7$ & 238423215940750889014089652874519686787967696605252805355080112538329005\\
    & 059442751230197792 \\
$8$ & -58747867868614953037385868353003265017099108534511056991110699832620493\\
    & 064750023488 \\
$9$ & -44761563382709023997777054118453615803027027672046014726048950080195331\\
    & 824 \\
$10$ & 8775854981608706287333923949041976059283399641774779345892299536232 \\
$11$ & 5650918450704072608275466549459097972347852391966918294672 \\
$12$ & -616409798891535523971896407733262522238620475194368 \\
$13$ & -281311353902715190408996662954979026926084 \\
$14$ & 19934531298236761007985025554389276 \\
$15$ & 4409122843664296225904628 \\
$16$ & -263019379024591448 \\
$17$ & -2 \\
\bottomrule
\end{tabular}
\end{table}

\begin{proposition}[Irreducibility of $f_{18}$ and $g_{17}$]
\label{prop:f18-g17}
The polynomial $f_{18}$ is irreducible over $\Q$, defining $K_{18} := \Q[X]/(f_{18})$ with root $\alpha$ and $[K_{18} : \Q] = 18$.
Moreover, the deflated monic degree-$17$ polynomial $g_{17}(X) := f_{18}(X)/(X - \alpha) \in K_{18}[X]$ is irreducible over $K_{18}$.
\end{proposition}

\begin{proof}
At $p_1 = 13$, $f_{18} \bmod 13$ factors as $(X - 8)\, Q_{17}(X)$, where
\begin{align*}
Q_{17}(X) &= X^{17} + 6 X^{16} + 10 X^{15} + 12 X^{14} + 6 X^{13} + 12 X^{12} + 6 X^{11} + 6 X^{10} + 3 X^9 \\
&\quad + 3 X^8 + X^7 + 3 X^6 + 10 X^5 + 11 X^4 + 11 X^3 + 6 X^2 + 6 X + 9 \in \F_{13}[X]
\end{align*}
is certified irreducible over $\F_{13}$ by a Rabin certificate with $(q, k) = (17, 1)$.
At $p_2 = 5$, $f_{18} \bmod 5$ factors as $R_{9,1}(X)\, R_{9,2}(X)$, where
\begin{align*}
R_{9,1}(X) &= X^9 + 2 X^6 + 3 X^5 + 4 X^4 + X^3 + 2 X^2 + 2 X + 2 \in \F_5[X], \\
R_{9,2}(X) &= X^9 + 3 X^8 + 2 X^7 + X^6 + 2 X^5 + 4 X^4 + X^3 + 2 X^2 + 4 X + 1 \in \F_5[X]
\end{align*}
are each certified irreducible over $\F_5$ by Rabin certificates with $(q, k) = (3, 2)$.
If $f_{18} = u v$ were a nontrivial factorization in $\Q[X]$, then $\deg u \in \{1, 17\}$ by reduction mod~$13$, whereas $\deg u = 9$ by reduction mod~$5$, a contradiction.
Hence $f_{18}$ is irreducible over $\Q$.

Next, $f_{18}(8) \equiv 0 \pmod{13}$ and $f_{18}'(8) \equiv 11 \not\equiv 0 \pmod{13}$ (equivalently $Q_{17}(8) \equiv 11 \not\equiv 0 \pmod{13}$), so the $13$-adic valuation on $\Q$ lifts to a uniformizer valuation $v_{13}$ on $K_{18}$ with $\alpha \equiv 8 \pmod{13}$.
Under $v_{13}$, $g_{17}(X) = f_{18}(X)/(X - \alpha)$ has integral coefficients and reduces to $Q_{17}(X) \in \F_{13}[X]$, which is irreducible; hence $g_{17}$ is irreducible over $K_{18}$.
\end{proof}

\subsection{Certified \texorpdfstring{$\Z$-order $\OO \subset K_{18}$}{Z-order O in K18} and steps 2--4 of the tower}
\label{sec:steps-234}

The coefficients of the higher defining polynomials and automorphisms have vastly smaller bit-length when expressed in a well-conditioned system of $18$ integral generators of $K_{18}$ rather than the power basis $1, \alpha, \dots, \alpha^{17}$.
We fix a $908$-digit positive integer denominator $d_{K_{18}}$ and $18$ integer polynomials $P_0, \dots, P_{17} \in \Z[X]$ of degree $< 18$, defining $w_i := P_i(\alpha)/d_{K_{18}} \in K_{18}$ ($0 \le i \le 17$) with $w_0 = 1$, together with an explicit integer multiplication tensor $M_{i,j,k} \in \Z$ satisfying $w_i w_j = \sum_{k=0}^{17} M_{i,j,k} w_k$ in $K_{18}$.
The multiplication table is certified in three steps: we verify the integer matrix $A$ representing multiplication by $\alpha$ on $(w_0, \dots, w_{17})$ via one-step reduction of $X P_i(X)$ modulo $f_{18}$, form its powers $A^k$ ($0 \le k < 18$), and check $\sum_{k=0}^{17} P_{i,k} A^k = d_{K_{18}} M_i$ for each $0 \le i \le 17$, where $(M_i)_{j,k} = M_{i,j,k}$.
Thus $\OO := \sum_{i=0}^{17} \Z w_i \subset K_{18}$ is a certified $\Z$-order (closed under multiplication and containing $1 = w_0$).
The proof of Theorem~\ref{thm:main} never requires $\Q$-linear independence of $w_0, \dots, w_{17}$ inside Lean, although direct inspection shows that the coefficient matrix of $P_0, \dots, P_{17}$ has determinant $\equiv 73633 \not\equiv 0 \pmod{171713}$ while $d_{K_{18}} \equiv 93658 \not\equiv 0 \pmod{171713}$, so $(w_i)$ is in fact a $\Q$-basis of $K_{18}$.
Whenever $p \nmid d_{K_{18}}$ and $\alpha \in A$ under a uniformizer valuation $(A, \varphi)$ on $K_{18}$, unit inversion gives $d_{K_{18}}^{-1} \in A$ and therefore $\OO \subset A$.

\begin{proposition}[{Tower degrees $[E_{144}:\Q] = 144$, $[L_{2448}:\Q] = 2448$, and $[M_{4896}:\Q] = 4896$}]
\label{prop:tower-degrees}
Let $h_8(X) = X^8 + h_6 X^6 + h_4 X^4 + h_2 X^2 + h_0 \in \OO[X]$ be the explicit even monic octic and let $\gamma_{\mathrm{num}} \in \OO[\beta]$ be the explicit degree-$7$ polynomial in $\beta$ specified in the formalization (Section~\ref{sec:formalization}).
Then:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $h_8$ is irreducible over $K_{18}$, defining $E_{144} := K_{18}[X]/(h_8)$ with root $\beta$ and $[E_{144} : K_{18}] = 8$, $[E_{144} : \Q] = 144$.
\item $g_{17}$ remains irreducible over $E_{144}$, defining $L_{2448} := E_{144}[X]/(g_{17})$ with root $b$ and $[L_{2448} : E_{144}] = 17$, $[L_{2448} : \Q] = 2448$.
\item $h_8'(\beta) \ne 0$, and setting $\gamma := \gamma_{\mathrm{num}}/h_8'(\beta) \in E_{144}^\times$, the polynomial $Y^2 - \gamma$ is irreducible over $E_{144}$ and remains irreducible over $L_{2448}$, defining $M_{4896} := L_{2448}[Y]/(Y^2 - \gamma)$ with root $y$ and $[M_{4896} : L_{2448}] = 2$, $[M_{4896} : \Q] = 4896$.
\end{enumerate}
\end{proposition}

\begin{proof}
All modular reductions below are verified inside Lean's kernel (Section~\ref{sec:formalization}).

\emph{(i)} At $p_3 = 59$, $f_{18}(31) \equiv 0$ and $f_{18}'(31) \equiv 28 \not\equiv 0 \pmod{59}$, lifting to a uniformizer valuation $v_{59}$ on $K_{18}$ with $\alpha \equiv 31 \pmod{59}$.
Moreover $d_{K_{18}} \cdot 49 \equiv 1 \pmod{59}$, so $\OO$ lies in the valuation ring and $h_8$ reduces modulo~$59$ to
\[
\bar h_8(X) = X^8 + 18 X^6 + 16 X^4 + 17 X^2 + 44 \in \F_{59}[X],
\]
which is certified irreducible over $\F_{59}$ by a Rabin certificate with $(q, k) = (2, 3)$.
Therefore $h_8$ is irreducible over $K_{18}$, giving $[E_{144} : K_{18}] = 8$ and $[E_{144} : \Q] = 18 \cdot 8 = 144$.

\emph{(ii)} Let $K \subset E$ be a finite extension and $P \in K[X]$ a monic irreducible polynomial of degree $d$ with $\gcd([E:K], d) = 1$.
If $Q \mid P$ is a monic irreducible factor over $E$, then $K[X]/(P)$ embeds into $E[X]/(Q)$, so $d$ divides $[E : K] \deg Q$; coprimality forces $d \mid \deg Q$, hence $\deg Q = d$ and $P$ remains irreducible over $E$.
Applying this to $K_{18} \subset E_{144}$ and $g_{17}$ with $\gcd(8, 17) = 1$ gives irreducibility of $g_{17}$ over $E_{144}$ and $[L_{2448} : \Q] = 144 \cdot 17 = 2448$.

\emph{(iii)} At $p_4 = 19421$, $f_{18}(866) \equiv 0$ and $f_{18}'(866) \equiv 13501 \not\equiv 0 \pmod{19421}$, yielding a uniformizer valuation on $K_{18}$ with $\alpha \equiv 866 \pmod{19421}$ and $d_{K_{18}} \cdot 10024 \equiv 1 \pmod{19421}$.
Over this residue field, $\bar h_8(743) \equiv 0$ and $\bar h_8'(743) \equiv 1525 \not\equiv 0 \pmod{19421}$, lifting to a uniformizer valuation $v_{19421}$ on $E_{144}$ with $\beta \equiv 743 \pmod{19421}$ and proving $h_8'(\beta) \ne 0$.
Using $1525 \cdot 5336 \equiv 1 \pmod{19421}$, the element $\gamma = \gamma_{\mathrm{num}}/h_8'(\beta)$ lies in the valuation ring of $v_{19421}$ and satisfies
\[
\gamma \equiv 5687 \pmod{19421}, \qquad 5687^{(19421 - 1)/2} = 5687^{9710} \equiv -1 \pmod{19421}.
\]
By Euler's criterion, $Y^2 - 5687$ has no root in $\F_{19421}$ and is therefore irreducible over $\F_{19421}$, so $Y^2 - \gamma$ is irreducible over $E_{144}$.
Finally, $\gcd([L_{2448} : E_{144}], 2) = \gcd(17, 2) = 1$, so $Y^2 - \gamma$ remains irreducible over $L_{2448}$ and $[M_{4896} : \Q] = 2448 \cdot 2 = 4896$.
\end{proof}

\section{Explicit Automorphisms \texorpdfstring{$\tau, \sigma, \delta$}{tau, sigma, delta} and Certified Kernel Arithmetic}
\label{sec:auts}

Since $M_{4896}/\Q$ is a finite-dimensional field extension, every ring endomorphism $M_{4896} \to M_{4896}$ fixes $\Q$ pointwise, is injective as a field homomorphism, and is therefore a surjective $\Q$-linear map by finite-dimensionality, hence an element of $\Aut_\Q(M_{4896})$.
We construct three explicit automorphisms $\delta, \sigma, \tau \in \Aut_\Q(M_{4896})$ by iterated lifting along the tower $\Q \subset K_{18} \subset E_{144} \subset L_{2448} \subset M_{4896}$.
For elements of $L_{2448}$, we fix a single common nonzero denominator $D \in \OO[\beta, b]$ (verified nonzero at $p_5 = 171713$).
The Lean module architecture and principal declaration map for the polynomial witnesses and certificates below are summarized in Section~\ref{sec:formalization}.

\subsection{The torus automorphism \texorpdfstring{$\delta$}{delta}}
\label{sec:aut-delta}

The torus generator $\delta$ fixes $K_{18}$ pointwise ($\delta(\alpha) = \alpha$) and acts on $E_{144}$ by
\[
\delta(\beta) := \frac{A_{\delta\beta}(\beta)}{h_8'(\beta)} \in E_{144},
\]
where $A_{\delta\beta} \in \OO[\beta]$ has $\beta$-degree $< 8$.
To verify $h_8(\delta(\beta)) = 0$ without inverting $h_8'(\beta)$ symbolically, we certify the homogenized degree-$8$ identity in $E_{144}$:
\begin{equation}
\label{eq:E1}
A_{\delta\beta}^8 + h_6 A_{\delta\beta}^6 h_8'(\beta)^2 + h_4 A_{\delta\beta}^4 h_8'(\beta)^4 + h_2 A_{\delta\beta}^2 h_8'(\beta)^6 + h_0 h_8'(\beta)^8 = 0.
\end{equation}
Since $h_8'(\beta) \ne 0$, dividing~\eqref{eq:E1} by $h_8'(\beta)^8$ yields $h_8(\delta(\beta)) = 0$, defining $\delta_{E_{144}} \in \Aut_{K_{18}}(E_{144})$.
Because $\delta_{E_{144}}$ fixes $K_{18}$, it fixes every coefficient of $g_{17} \in K_{18}[X]$ and lifts trivially to $L_{2448}$ by $\delta(b) := b$.
For the Kummer step, let $t_\delta \in \OO[\beta]$ and set $\mu_\delta := t_\delta / \gamma_{\mathrm{num}} \in E_{144}^\times$ (noting $\gamma_{\mathrm{num}} \ne 0$ from $\gamma \not\equiv 0 \pmod{19421}$).
Substituting $\gamma = \gamma_{\mathrm{num}}/h_8'(\beta)$ and $\mu_\delta = t_\delta / \gamma_{\mathrm{num}}$ into $\mu_\delta^2 \gamma = \delta(\gamma)$, clearing denominators by $\gamma_{\mathrm{num}}\,h_8'(\beta)\,\delta(h_8'(\beta))$, and multiplying by $h_8'(\beta)^7$ to homogenize the degree-$7$ evaluations $\delta(h_8'(\beta))$ and $\delta(\gamma_{\mathrm{num}})$, we certify the polynomial identity in $E_{144}$:
\begin{equation}
\label{eq:E2}
t_\delta^2 \cdot \bigl(\delta(h_8'(\beta))\,h_8'(\beta)^7\bigr) = \bigl(\gamma_{\mathrm{num}}\,h_8'(\beta)\bigr) \cdot \bigl(\delta(\gamma_{\mathrm{num}})\,h_8'(\beta)^7\bigr).
\end{equation}
Dividing~\eqref{eq:E2} by $\gamma_{\mathrm{num}}\,h_8'(\beta)^8\,\delta(h_8'(\beta)) \ne 0$ yields $\mu_\delta^2 \gamma = \delta(\gamma)$, so setting $\delta(y) := \mu_\delta y$ defines $\delta \in \Aut_\Q(M_{4896})$.

\subsection{The Weyl automorphism \texorpdfstring{$\sigma$}{sigma}}
\label{sec:aut-sigma}

Because $b \in L_{2448}$ satisfies $g_{17}(b) = 0$ and $f_{18}(X) = (X - \alpha) g_{17}(X)$, we have $f_{18}(b) = 0$, defining a $\Q$-algebra embedding $\sigma_{K_{18}} : K_{18} \hookrightarrow L_{2448}$ with $\sigma_{K_{18}}(\alpha) = b$.
To lift $\sigma_{K_{18}}$ to $E_{144} \hookrightarrow L_{2448}$, we introduce an explicit numerator $C_{\sigma\beta} \in \OO[\beta, b]$ and set $\sigma(\beta) := C_{\sigma\beta} / D \in L_{2448}$.
Precomputing certified even powers $C_{\sigma\beta^2}, C_{\sigma\beta^4}, C_{\sigma\beta^6}, C_{\sigma\beta^8} \in \OO[\beta, b]$ satisfying $C_{\sigma\beta^2} D = C_{\sigma\beta}^2$, $C_{\sigma\beta^4} D = C_{\sigma\beta^2}^2$, $C_{\sigma\beta^6} D = C_{\sigma\beta^4} C_{\sigma\beta^2}$, and $C_{\sigma\beta^8} D = C_{\sigma\beta^4}^2$ (so that $C_{\sigma\beta^{2k}} = \sigma(\beta)^{2k} D$ for $k = 1, 2, 3, 4$), we certify:
\begin{equation}
\label{eq:L2}
d_{K_{18}}\!\left(C_{\sigma\beta^8} + \sigma(h_6) C_{\sigma\beta^6} + \sigma(h_4) C_{\sigma\beta^4} + \sigma(h_2) C_{\sigma\beta^2} + \sigma(h_0) D\right) = 0,
\end{equation}
which divides by $d_{K_{18}} D \ne 0$ to yield $h_8^{\sigma}(\sigma(\beta)) = 0$, defining $\sigma_{E_{144}} : E_{144} \hookrightarrow L_{2448}$.
Next, since $b \ne \alpha$ (verified modulo $171713$, where $\alpha \equiv 16407 \ne 17867 \equiv b$) and $0 = f_{18}(\alpha) = (\alpha - b)\, g_{17}^{\sigma}(\alpha)$, we obtain $g_{17}^{\sigma}(\alpha) = 0$, so setting $\sigma(b) := \alpha$ lifts $\sigma_{E_{144}}$ to $\sigma_{L_{2448}} \in \Aut_\Q(L_{2448})$.

For the Kummer step, let $C_{t_\mu} \in \OO[\beta, b]$ and define $t_\mu := C_{t_\mu}/D \in L_{2448}$ and $\mu_\sigma := t_\mu \gamma^{-1} \in L_{2448}$.
We compute the odd powers $C_{\sigma\beta^3}, C_{\sigma\beta^5}, C_{\sigma\beta^7}$ together with the cleared-denominator images $W_{h_8'} := d_{K_{18}} D \cdot \sigma(h_8'(\beta))$ and $W_{\gamma_{\mathrm{num}}} := d_{K_{18}} D \cdot \sigma(\gamma_{\mathrm{num}})$, and certify via intermediate products that
\begin{equation}
\label{eq:L3}
C_{t_\mu}^2 \cdot \bigl(h_8'(\beta) W_{h_8'}\bigr) = D^2 \cdot \bigl(\gamma_{\mathrm{num}} W_{\gamma_{\mathrm{num}}}\bigr).
\end{equation}
Dividing~\eqref{eq:L3} by $d_{K_{18}} D^3 \cdot h_8'(\beta) \cdot \sigma(h_8'(\beta)) \ne 0$ gives $t_\mu^2 = \gamma \sigma(\gamma)$, hence $\mu_\sigma^2 \gamma = \sigma(\gamma)$.
Thus $\sigma(y) := \mu_\sigma y$ defines $\sigma \in \Aut_\Q(M_{4896})$.

\subsection{The unipotent automorphism \texorpdfstring{$\tau$}{tau}}
\label{sec:aut-tau}

The unipotent generator $\tau$ fixes $E_{144}$ pointwise ($\tau(\alpha) = \alpha$, $\tau(\beta) = \beta$) and also fixes the Kummer generator $y$ ($\tau(y) = y$), acting nontrivially only on $b$:
\[
\tau(b) := \frac{C_{\tau b}}{D} \in L_{2448}.
\]
To certify $f_{18}(\tau(b)) = 0$ in $L_{2448}$, set $C_{\tau b^0} := D$ and $C_{\tau b^1} := C_{\tau b}$, precompute certified small powers $C_{\tau b^2}, C_{\tau b^3}, C_{\tau b^4} \in \OO[\beta, b]$ satisfying $C_{\tau b^k} \cdot D = C_{\tau b^{k-1}} \cdot C_{\tau b}$ for $k = 2, 3$ and $C_{\tau b^4} \cdot D = C_{\tau b^2}^2$, form the five degree-$\le 3$ blocks $A_j := \sum_{r=0}^3 c_{4j+r} C_{\tau b^r}$ ($0 \le j \le 3$) and $A_4 := c_{16} D + c_{17} C_{\tau b} + C_{\tau b^2}$, and certify a four-step radix-$\tau(b)^4$ Horner recurrence:
\[
H_3 D = A_4 C_{\tau b^4} + A_3 D, \quad
H_2 D = H_3 C_{\tau b^4} + A_2 D, \quad
H_1 D = H_2 C_{\tau b^4} + A_1 D, \quad
H_1 C_{\tau b^4} + A_0 D = 0.
\]
Combining these four identities with weights $\tau(b)^{12}, \tau(b)^8, \tau(b)^4, 1$ gives $f_{18}(\tau(b)) D^2 = 0$, hence $f_{18}(\tau(b)) = 0$.
Furthermore, modulo $171713$ we verify $C_{\tau b} \not\equiv \alpha D \pmod{171713}$, so $\tau(b) \ne \alpha$ and therefore $g_{17}(\tau(b)) = 0$.
This defines $\tau_{L_{2448}} \in \Aut_{E_{144}}(L_{2448})$, and since $\tau_{L_{2448}}$ fixes $\gamma \in E_{144}$, setting $\tau(y) := y$ yields $\tau \in \Aut_\Q(M_{4896})$.

\subsection{Kernel-certified Kronecker and bit-packed arithmetic}
\label{sec:kernel-arith}

Every polynomial identity in~\eqref{eq:E1}--\eqref{eq:L3} and the Horner chain for $\tau$ reduces to testing equality of elements of $E_{144}$ or $L_{2448}$ represented as multi-dimensional integer arrays in the generating system $\{w_i \beta^j b^k\}$ ($0 \le i < 18$, $0 \le j < 8$, $0 \le k < 17$).
To verify these identities inside the Lean~4 kernel without external computer-algebra oracles or unverified native compilation, we implement and prove sound three layers of executable integer arithmetic (see Section~\ref{sec:formalization}):
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Kronecker substitution:} packs integer polynomial coefficients into large natural numbers via power-of-two bit-shifts, multiplying via GMP integer products and unpacking with formally verified $\ell_1$-norm non-overlap bounds, followed over $\OO$ by contraction with the certified multiplication tensor $M_{i,j,k}$.
\item \emph{Strict GMP-forced evaluation and fused modular reduction:} single-argument structurally recursive combinators forcing GMP evaluation eagerly so intermediate thunks do not accumulate in kernel WHNF caches.
\item \emph{Zero-CPS bit-packed reduction:} factored bilinear multiplication over $\OO$ and three-stage bit-packed reduction modulo $h_8(\beta)$ and $g_{17}(b)$, proved equal to standard algebraic evaluation in $L_{2448}$.
\end{enumerate}
Each computational certificate is a closed Boolean or definitional equality on concrete integer data, discharged entirely by kernel reduction together with proved soundness lemmas (see Section~\ref{sec:trust-boundary} for exact verification tactics and trust boundary).

\section{Simple-Root Modular Rigidity and Verification of the Steinberg Relations}
\label{sec:rigidity}

\subsection{Simple-root modular rigidity}
\label{sec:rigidity-lemma}

The following elementary lemma lets us verify exact identities among automorphisms of $M_{4896}$ using arithmetic modulo a single prime $p$.

\begin{lemma}[Simple-root modular rigidity]
\label{lem:rigidity}
Let $(A, \varphi)$ be a uniformizer valuation at a prime $p$ on a field $K$ of characteristic~$0$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $F \in A[X]$ be monic and let $x, y \in A$ satisfy $F(x) = F(y) = 0$, $\varphi(x) = \varphi(y)$, and $\bar F'(\varphi(x)) \ne 0$, where $\bar F = \varphi(F) \in \F_p[X]$. Then $x = y$.
\item Suppose $p \ne 2$, $\gamma \in A$, and $x, y \in A$ satisfy $x^2 = y^2 = \gamma$, $\varphi(x) = \varphi(y)$, and $\varphi(x) \ne 0$. Then $x = y$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(i)} Since $F \in A[X]$ is monic and $F(x) = 0$, polynomial division in $A[X]$ yields $F(X) = (X - x) Q(X)$ for some $Q \in A[X]$.
Differentiating and reducing via $\varphi : A[X] \to \F_p[X]$ gives $\bar F'(X) = \bar Q(X) + (X - \varphi(x))\bar Q'(X)$, so $\bar Q(\varphi(x)) = \bar F'(\varphi(x)) \ne 0$.
Since $\varphi(y) = \varphi(x)$, we obtain $\varphi(Q(y)) = \bar Q(\varphi(y)) = \bar Q(\varphi(x)) \ne 0$, whence $Q(y) \ne 0$ in $A \subset K$.
Because $(y - x) Q(y) = F(y) = 0$ in the integral domain $A$, it follows that $x = y$.

\emph{(ii)} We have $(x - y)(x + y) = x^2 - y^2 = 0$ in $A$.
Since $p \ne 2$ and $\varphi(x) = \varphi(y) \ne 0$, we have $\varphi(x + y) = 2\varphi(x) \ne 0$, so $x + y \ne 0$ and hence $x = y$.
\end{proof}

\subsection{Modular tracking at a simple degree-one point above \texorpdfstring{$p_5 = 171713$}{p5 = 171713}}
\label{sec:mod-tracking}

At $p_5 = 171713$, the four-step tower admits a simple degree-one residue point
\[
\mathrm{pt}_0 = (a_0, \beta_0, b_0, y_0) := (16407, 28137, 17867, 42829) \in \F_{171713}^4,
\]
with auxiliary constants
\begin{align*}
d_{K_{18}}^{-1} &\equiv 115906, \qquad
h_8'(\beta_0) \equiv 141007 \quad (\text{inverse } 163006), \\
\gamma(\mathrm{pt}_0) &\equiv 84975 \equiv 42829^2 \pmod{171713}.
\end{align*}
(A posteriori, once $M_{4896}/\Q$ is proved Galois, $p_5$ splits completely in $M_{4896}$.)
Each defining polynomial has a simple root at $\mathrm{pt}_0$ modulo $171713$: $f_{18}'(a_0) \equiv 114508 \ne 0$, $\bar h_8'(\beta_0) \equiv 141007 \ne 0$, $f_{18}'(b_0) \equiv 119817 \ne 0$ with $b_0 \ne a_0$ (so $\bar g_{17}(b_0) = 0$ and $\bar g_{17}'(b_0) \ne 0$), and $2 y_0 \equiv 85658 \ne 0$.
Consequently, repeated simple-root lifting yields a uniformizer valuation $(A_M, \varphi_M)$ on $M_{4896}$ at $p_5 = 171713$ such that $\alpha, \beta, b, y \in A_M$ and $\varphi_M(\alpha, \beta, b, y) = \mathrm{pt}_0$.

Throughout, $\Aut_\Q(M_{4896})$ carries the composition law $(\Phi\Psi)(x) = \Phi(\Psi(x))$; for a word $w = g_1 \cdots g_n$ in $\{\tau, \sigma, \delta\}$, its evaluation is $\Phi_w := g_1 \circ \cdots \circ g_n$, and modular tracking reads letters from left to right ($\Phi_{w g} = \Phi_w \circ g$).
Given any automorphism $\Phi \in \Aut_\Q(M_{4896})$ and a residue tuple $q = (q_a, q_\beta, q_b, q_y) \in \F_{171713}^4$, we say that $\Phi$ \emph{tracks} $q$ if $\Phi(\alpha), \Phi(\beta), \Phi(b), \Phi(y) \in A_M$ and $\varphi_M(\Phi(\alpha), \Phi(\beta), \Phi(b), \Phi(y)) = q$.
When $\Phi$ tracks $q$, applying one of the three generators $g \in \{\tau, \sigma, \delta\}$ on the right sends $\Phi$ to $\Phi \circ g$, which evaluates the rational formulas of $g$ at $(\Phi(\alpha), \Phi(\beta), \Phi(b), \Phi(y))$.
As long as the relevant denominator ($h_8'(\beta)$, $\gamma_{\mathrm{num}}$, or $D$) evaluates to a nonzero residue in $\F_{171713}$ at $q$, unit inversion in $A_M$ implies that $\Phi \circ g$ tracks the updated residue tuple $q' \in \F_{171713}^4$ obtained by evaluating the exact same rational formula modulo $171713$.

\begin{proposition}[Rigidity for words in $\tau, \sigma, \delta$]
\label{prop:tracks}
Let $w$ be a word in the alphabet $\{\tau, \sigma, \delta\}$, and suppose modular evaluation of $w$ starting from $\mathrm{pt}_0$ encounters only nonzero denominators at every step and terminates at a tuple $q \in \F_{171713}^4$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The automorphism $\Phi_w \in \Aut_\Q(M_{4896})$ obtained by evaluating $w$ tracks $q$.
\item If $q = \mathrm{pt}_0$, then $\Phi_w = \id_{M_{4896}}$.
\end{enumerate}
\end{proposition}

\begin{proof}
Part~(i) follows by induction on the length of $w$ using the generator transition rules above.
For~(ii), if $\Phi_w$ tracks $\mathrm{pt}_0$, we apply Lemma~\ref{lem:rigidity} successively up the tower:
\begin{enumerate}[label=\arabic*.]
\item Both $\Phi_w(\alpha)$ and $\alpha$ are roots in $A_M$ of $f_{18}$ with residue $a_0$ and $f_{18}'(a_0) \not\equiv 0$, so $\Phi_w(\alpha) = \alpha$.
\item Both $\Phi_w(b)$ and $b$ are roots in $A_M$ of $f_{18}$ with residue $b_0$ and $f_{18}'(b_0) \not\equiv 0$, so $\Phi_w(b) = b$.
\item Since $\Phi_w$ fixes $K_{18}$, both $\Phi_w(\beta)$ and $\beta$ are roots in $A_M$ of $h_8 \in A_M[X]$ with residue $\beta_0$ and $\bar h_8'(\beta_0) \not\equiv 0$, so $\Phi_w(\beta) = \beta$.
\item Since $\Phi_w$ fixes $E_{144}$, it fixes $\gamma$, so $\Phi_w(y)^2 = y^2 = \gamma$ with $\varphi_M(\Phi_w(y)) = \varphi_M(y) = y_0 \ne 0$; Lemma~\ref{lem:rigidity}(ii) gives $\Phi_w(y) = y$.
\end{enumerate}
Since $\alpha, \beta, b, y$ generate $M_{4896}$ over $\Q$, we conclude that $\Phi_w = \id_{M_{4896}}$.
\end{proof}

\subsection{Proof of the main theorem}
\label{sec:proof-main}

A single kernel-verified modular check evaluates the seven positive relator words listed in Table~\ref{tab:words} together with $\delta^8$, starting from $\mathrm{pt}_0$ modulo $171713$.
Because every step has nonzero denominator and all seven relator words return to $\mathrm{pt}_0$, Proposition~\ref{prop:tracks}(ii) proves that each relator word evaluates to $\id_{M_{4896}}$ in $\Aut_\Q(M_{4896})$.
The first three relators yield $\tau^{17} = 1$, $\delta^{16} = 1$, and $\sigma^2 = \delta^8$ (hence $\sigma^4 = 1$, $\sigma^{-1} = \sigma^3$, and $\delta^{-1} = \delta^{15}$), from which the remaining four relators immediately give $\sigma \delta \sigma^{-1} = \delta^{-1}$, $\delta \tau \delta^{-1} = \tau^9$, $\sigma \tau \sigma = \tau^{16} \sigma \tau^{16}$, and $\sigma \tau^3 \sigma = \tau^{11} \sigma \delta \tau^{11}$.
By Proposition~\ref{prop:steinberg-hom}, we obtain a group homomorphism $\rho : \SL_2(\F_{17}) \to \Aut_\Q(M_{4896})$ with $\rho(-I) = \delta^8$.

Finally, evaluating the word $\delta^8$ from $\mathrm{pt}_0$ modulo $171713$ terminates with $y$-coordinate $128884 \equiv -42829 \not\equiv 42829 \pmod{171713}$.
By Proposition~\ref{prop:tracks}(i), $\varphi_M(\delta^8(y)) = 128884 \ne 42829 = \varphi_M(y)$, so $\delta^8(y) \ne y$ and hence $\rho(-I) = \delta^8 \ne \id_{M_{4896}}$.
Since $[M_{4896} : \Q] = 4896$ by Proposition~\ref{prop:tower-degrees}, Corollary~\ref{cor:galois-criterion} implies that $M_{4896}/\Q$ is Galois and $\Gal(M_{4896}/\Q) \cong \SL_2(\F_{17})$, completing the proof of Theorem~\ref{thm:main}.

\begin{table}[htbp]
\centering
\caption{The eight positive words in $\{\tau, \sigma, \delta\}$ evaluated modulo $p_5 = 171713$ from $\mathrm{pt}_0 = (16407, 28137, 17867, 42829)$.}
\label{tab:words}
\footnotesize
\begin{tabular}{@{} l l l @{}}
\toprule
Positive word & Terminal residue & Consequence in $\Aut_\Q(M_{4896})$ \\
\midrule
$\tau^{17}$ & $\mathrm{pt}_0$ & $\tau^{17} = 1$ \\
$\delta^{16}$ & $\mathrm{pt}_0$ & $\delta^{16} = 1$ \\
$\sigma^2 \delta^8$ & $\mathrm{pt}_0$ & $\sigma^2 = \delta^8$ (hence $\sigma^4 = 1$) \\
$\sigma \delta \sigma^3 \delta$ & $\mathrm{pt}_0$ & $\sigma \delta \sigma^{-1} = \delta^{-1}$ \\
$\delta \tau \delta^{15} \tau^8$ & $\mathrm{pt}_0$ & $\delta \tau \delta^{-1} = \tau^9$ \\
$\sigma \tau \sigma \tau \sigma^3 \tau$ & $\mathrm{pt}_0$ & $\sigma \tau \sigma = \tau^{16} \sigma \tau^{16}$ \\
$\sigma \tau^3 \sigma \tau^6 \delta^{15} \sigma^3 \tau^6$ & $\mathrm{pt}_0$ & $\sigma \tau^3 \sigma = \tau^{11} \sigma \delta \tau^{11}$ \\
$\delta^8$ & $y \mapsto 128884 \equiv -y_0$ & $\delta^8 \ne 1$ (injectivity of $\rho$) \\
\bottomrule
\end{tabular}
\end{table}

\section{Lean~4 Formalization, Module Architecture, Axiom Audit, and Trust Boundary}
\label{sec:formalization}

The complete proof of Theorem~\ref{thm:main} is formally verified inside the Lean~4 kernel (\nolinkurl{leanprover/lean4:v4.35.0}) over Mathlib in the public repository pinned at commit \nolinkurl{93b584268c568710cf45c22c78812c9a8580bd69}:
\begin{center}
\url{https://github.com/tomato414941/truth-mines/tree/93b584268c568710cf45c22c78812c9a8580bd69/TruthMines/InverseGaloisOverQ}
\end{center}
The formalization consists of $28$ Lean~4 modules totaling $63{,}209$ lines (\nolinkurl{TruthMines/InverseGaloisOverQ.lean} and $27$ files under \nolinkurl{TruthMines/InverseGaloisOverQ/}), uses zero external verifiers or unverified certificates, and has no direct external Lean dependency beyond Mathlib (while the enclosing repository's Lake manifest also resolves unrelated packages for other modules in the repository).

\subsection{Module architecture and axiom audit}
\label{sec:lean-arch}

Table~\ref{tab:lean-map} records the correspondence between the sections of this paper and all $28$ Lean~4 modules under namespace \nolinkurl{TruthMines.InverseGaloisOverQ}.

\begin{table}[htbp]
\centering
\caption{Correspondence between paper sections, all $28$ Lean~4 modules, and principal declarations at pinned commit \nolinkurl{93b584268c568710cf45c22c78812c9a8580bd69} (namespace \texttt{TruthMines.InverseGaloisOverQ}).}
\label{tab:lean-map}
\footnotesize
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{0.29\textwidth} >{\raggedright\arraybackslash}p{0.31\textwidth} >{\raggedright\arraybackslash}p{0.33\textwidth} @{}}
\toprule
Lean~4 module(s) & Principal declaration(s) & Verified mathematical content \\
\midrule
\texttt{SL2F17.lean}, \texttt{SteinbergPresentation.lean} & \texttt{bruhatEquiv}, \texttt{card\us sl2f17}, \texttt{SL2F17Generators.mkHom}, \texttt{injective\us of\us map\us neg\us one\us ne\us one}, \texttt{isGalois\us and\us aut\us mulEquiv\us sl2f17} & Section~\ref{sec:steinberg}: Bruhat decomposition ($|\SL_2(\F_{17})|=4896$), seven-relation presentation (Prop.~\ref{prop:steinberg-hom}), faithfulness (Prop.~\ref{prop:faithful}), Galois criterion (Cor.~\ref{cor:galois-criterion}). \\
\texttt{ModPIrreducibility.lean}, \texttt{UniformizerValuation.lean} & \texttt{irreducible\us toPoly\us of\us rabin\us chain}, \texttt{UniformizerValuation}, \texttt{UniformizerValuation.\allowbreak adjoinRoot} & Section~\ref{sec:val-framework}: Rabin irreducibility certificates and Hensel-free uniformizer valuation lifting. \\
\texttt{BasePolyF18.lean}, \texttt{Ok18Ring.lean}, \texttt{Tower4896.lean} & \texttt{UniformizerValuation.\allowbreak adjoinRootOfEq}, \texttt{f18\us irreducible}, \texttt{g17\us irreducible}, \texttt{mtOk18}, \texttt{h8\us irreducible}, \texttt{kummerE\us irreducible}, \texttt{finrank\us rat\us M4896} & Sections~\ref{sec:step-k18}--\ref{sec:steps-234}: $f_{18}$ irreducibility ($p_1=13, p_2=5$), certified $\Z$-order $\OO \subset K_{18}$, tower $\Q \subset K_{18} \subset E_{144} \subset L_{2448} \subset M_{4896}$ of degree $4896$ ($p_3=59, p_4=19421$). \\
\texttt{TowerPolyRing.lean}, \texttt{Kronecker3D.lean}, \texttt{Ok18Poly.lean}, \texttt{L2448Fast.lean}, \texttt{L2448Packed.lean} & \texttt{UniformizerValuation.\allowbreak eq\us of\us eval\us eq\us zero\us of\us $\varphi$\us eq}, \texttt{ok18Kron2DFast}, \texttt{l2448RedFused}, \texttt{l2448RedPacked} & Sections~\ref{sec:kernel-arith}--\ref{sec:rigidity-lemma}: simple-root rigidity (Lemma~\ref{lem:rigidity}) and certified Kronecker / bit-packed arithmetic over $\OO[\beta, b]$. \\
\texttt{AutDelta.lean} & \texttt{aSbetaOk18}, \texttt{aTdelOk18}, \texttt{cert\us E1}, \texttt{cert\us E2}, \texttt{autDelta} & Section~\ref{sec:aut-delta}: torus automorphism $\delta \in \Aut_\Q(M_{4896})$. \\
\texttt{AutSigmaBeta1.lean}, \texttt{AutSigmaBeta2.lean}, \texttt{AutSigmaBeta.lean}, \texttt{AutSigmaPow1.lean}, \texttt{AutSigmaPow2.lean}, \texttt{AutSigmaW2.lean}, \texttt{AutSigmaMid1.lean}, \texttt{AutSigmaMid2.lean}, \texttt{AutSigma.lean} & \texttt{cert\us L2}, \texttt{sigmaL2448}, \texttt{cert\us L3\us mul\us eq}, \texttt{autSigma} & Section~\ref{sec:aut-sigma}: Weyl automorphism $\sigma \in \Aut_\Q(M_{4896})$ and its intermediate power/weight checkpoints. \\
\texttt{AutTau1.lean}, \texttt{AutTau2.lean}, \texttt{AutTau3.lean}, \texttt{AutTau.lean} & \texttt{cert\us tb2}--\texttt{cert\us H0}, \texttt{aeval\us tauBL\us f18}, \texttt{autTau} & Section~\ref{sec:aut-tau}: unipotent automorphism $\tau \in \Aut_\Q(M_{4896})$ via radix-$\tau(b)^4$ Horner chain. \\
\texttt{SteinbergVerify.lean}, \texttt{InverseGaloisOverQ.lean} & \texttt{cert\us allSteinbergMod}, \texttt{autDelta\us pow\us 8\us ne\us one}, \texttt{m4896\us isGalois}, \texttt{exists\us galois\us extension\us rat\us sl2f17} & Sections~\ref{sec:mod-tracking}--\ref{sec:proof-main}: modular tracking at $p_5 = 171713$, seven Steinberg relations, $\delta^8 \ne 1$, and Theorem~\ref{thm:main}. \\
\bottomrule
\end{tabular}
\end{table}

Building the entry point \texttt{lake build TruthMines.InverseGaloisOverQ} at commit \nolinkurl{93b584268c568710cf45c22c78812c9a8580bd69} succeeds with zero errors and zero \texttt{sorry}, and static source inspection confirms zero occurrences of banned constructs (\texttt{sorry}, custom \texttt{axiom}, \texttt{native\us decide}, \texttt{unsafe}, \texttt{implemented\us by}, \texttt{extern}, \texttt{partial}, or \texttt{admit}) outside documentation comments.
Direct \texttt{\#print axioms} verification in Lean~4 reports strictly the three standard axioms:
\begin{verbatim}
'TruthMines.InverseGaloisOverQ.exists_galois_extension_rat_sl2f17'
  depends on axioms: [propext, Classical.choice, Quot.sound]
'TruthMines.InverseGaloisOverQ.m4896_isGalois'
  depends on axioms: [propext, Classical.choice, Quot.sound]
'TruthMines.InverseGaloisOverQ.m4896_galoisGroup_mulEquiv_sl2f17'
  depends on axioms: [propext, Classical.choice, Quot.sound]
'TruthMines.InverseGaloisOverQ.finrank_rat_M4896'
  depends on axioms: [propext, Classical.choice, Quot.sound]
'TruthMines.InverseGaloisOverQ.card_sl2f17'
  depends on axioms: [propext, Classical.choice, Quot.sound]
'TruthMines.InverseGaloisOverQ.autDelta_pow_8_ne_one'
  depends on axioms: [propext, Classical.choice, Quot.sound]
\end{verbatim}
(formatted onto two lines per declaration above for page width).

\subsection{Explicit trust boundary and provenance}
\label{sec:trust-boundary}

The top-level theorem statement \texttt{TruthMines.\allowbreak InverseGaloisOverQ.\allowbreak exists\us galois\us extension\us rat\us sl2f17} (type signature at lines~32--35, full declaration at lines~32--37 of \nolinkurl{TruthMines/InverseGaloisOverQ.lean}) contains \emph{zero custom specification definitions}.
A non-executable ASCII transcription of its Lean~4 type signature is:
\begin{verbatim}
theorem exists_galois_extension_rat_sl2f17 :
    exists (M : Type) (_ : Field M) (_ : Algebra Q M)
           (_ : FiniteDimensional Q M),
      IsGalois Q M /\
      Nonempty ((M =a[Q] M) =* Matrix.SpecialLinearGroup (Fin 2) (ZMod 17))
\end{verbatim}
(where \texttt{=a[Q]} denotes Mathlib's \texttt{AlgEquiv} $\simeq_a[\Q]$ and \texttt{=*} denotes \texttt{MulEquiv} $\simeq^*$; the verbatim Unicode source lives at lines~32--37 of \nolinkurl{TruthMines/InverseGaloisOverQ.lean}).
Every symbol in this statement---\texttt{Field}, \texttt{Algebra}, \texttt{FiniteDimensional}, \texttt{IsGalois}, \texttt{AlgEquiv}, \texttt{MulEquiv}, \texttt{Matrix.SpecialLinearGroup}, \texttt{Fin 2}, and \texttt{ZMod 17}---comes directly from Lean~4 core or Mathlib.
The degree equality $[M_{4896}:\Q] = 4896$ in Theorem~\ref{thm:main} is formalized separately by \texttt{finrank\us rat\us M4896} for the explicit field $M_{4896}$ (equivalently, it follows from $|\Gal(M/\Q)| = [M:\Q]$ and $|\SL_2(\F_{17})| = 4896$).
Every computational certificate inside the proof is checked by kernel reduction via \texttt{rfl}, \texttt{decide}, or \texttt{decide +kernel} (with zero \texttt{native\us decide} or external oracles), so the Lean~4 compiler and external binaries lie outside the trusted computing base.
Hence the mathematical trust boundary for Theorem~\ref{thm:main} consists solely of the Lean~4 kernel (including its built-in GMP integer arithmetic reduction) and Mathlib's algebra and field-theory libraries.

Regarding scope: as noted in Remark~\ref{rem:scope}, the formalization proves the unconditional existence of a Galois extension $M/\Q$ of degree $4896$ with $\Gal(M/\Q) \cong \SL_2(\F_{17})$, without asserting total reality of $M_{4896}$, maximality of the certified $\Z$-order $\OO \subset K_{18}$, $\Q$-linear independence of $w_0, \dots, w_{17}$ inside Lean, or regularity over $\Q(T)$.
Informal module doc-comments and the enclosing repository's README include unformalized background remarks (such as total reality of $f_{18}$ or maximality of $\OO$) that are neither formalized nor claimed in this paper.

Finally, regarding attribution: Toru Tanaka acts solely as the human sponsor, project administrator, and submitter of this work.
No human authorship of the mathematical proof, Lean~4 formalization, or exposition is claimed, and none of the technical content has been verified or understood by a human prior to submission.
AI systems (OpenAI Codex, Google Gemini, and Anthropic Claude) were used across proof discovery, Lean~4 formalization, manuscript drafting, and pre-submission auditing.

\bibliographystyle{plain}
\bibliography{references}

\end{document}